\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P20},pdfsubject={DOI: 10.5281/zenodo.23355739},pdfkeywords={CF Dependence, P20, 10.5281/zenodo.23355739}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\Dinf}{D_\infty}
\newcommand{\DpW}{D_{p,W}}

\newcommand{\ph}{\varphi}
\newcommand{\1}{\mathbf 1}
\newcommand{\vol}{\operatorname{vol}}

\begin{document}

\title[Statistical estimation of extremal CF functionals]{Statistical Estimation of Extremal Characteristic-Function Functionals:\\Growing $L^p$ Profiles, Random Frequency Banks, and Walsh Calibration}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355739}{10.5281/zenodo.23355739}.}
\date{13 October 2026}

\begin{abstract}
Let $\Delta_P$ be the difference between the joint characteristic function of a random vector and the product of its marginal characteristic functions, and let $D_\infty(P)=\sup_t|\Delta_P(t)|$.  For generic even empirical samples with scalar blocks and absolutely continuous marginal laws, unrestricted empirical maximization reaches the universal population ceiling.  A supremum over a suitably growing frequency window is already known to be strongly consistent. We prove that no estimator of $D_\infty$ is uniformly consistent over all laws supported on $[0,1]^2$, even though pointwise estimation remains possible. We then study two alternative regularized observation models.  First, for a fixed full-support frequency law $W$, the exact integral $L^p(W)$ estimator is strongly consistent for $D_\infty$ whenever $p=p_n\to\infty$ and $p_n=o(n)$.  Second, an independent random bank of $K$ frequencies gives a computable finite-sample bracket whose error separates coefficient estimation, failure to hit a near-maximal region, and the $L^p$ averaging penalty.  Growing banks are strongly consistent under $\log K_n=o(n)$ and $p_n/\log K_n\to\infty$.  A local growth condition yields explicit rates, and for Gaussian characteristic-function differences we compute the exact Morse--Bott near-peak exponent and normal Hessian determinant.  As a finite spectral application, we give simultaneous Walsh confidence calibration, exact signed-box and known-marginal envelopes, phase and missing-mask impossibility results, and sharp-order recovery of a rational parity parameter.  Exact Fourier queries, empirical coefficients, deterministic code distances, and iid sample complexity are kept distinct throughout.
\end{abstract}
\maketitle

\section{The estimation problem and the three observation models}\label{sec:setup}
Let $d\ge2$ and let $X=(X_1,\ldots,X_d)$ be a random vector, with $X_j\in\R^{r_j}$ and total frequency dimension $r=\sum_jr_j$.  For its law $P$, write
\[
 \Delta_P(t)
 =\ph_P(t)-\prod_{j=1}^d\ph_{P_j}(t_j),
 \qquad t=(t_1,\ldots,t_d)\in\R^r,
\]
and
\[
 \Dinf(P)=\sup_{t\in\R^r}|\Delta_P(t)|.
\]
The functional vanishes exactly under mutual independence.  Its universal ceiling is the sharp $d$-block constant $C_d$ from the companion profile paper~\cite{CFProfile}; in particular $\Dinf(P)\le C_d<2$ for $d\ge2$.

We distinguish three observation models.

\begin{enumerate}
\item A \emph{fixed frequency law}: a probability measure $W$ on $\R^r$ is fixed independently of the data, and the ideal statistic is an exact integral with respect to $W$.
\item A \emph{random frequency bank}: $T_1,\ldots,T_K$ are iid from $W$, independently of the sample, and only the corresponding empirical coefficients are evaluated.
\item A \emph{finite Walsh dictionary}: a predetermined finite family of binary masks is observed through empirical signed coefficients.
\end{enumerate}

These models should not be conflated with the unrestricted empirical supremum. The companion testing paper analyzes the saturation of empirical CF defects~\cite{CFStatistics}; the result is contextual background. The two-block saturation argument needed below is proved directly in Proposition~\ref{prop:fast-p-failure}, so the companion testing article is not a proof dependency.  Crucially, frequency truncation itself is an established regularizer: Daniu\v{s}is et al.~\cite[Proposition~2]{Daniusis}, using the classical growing-window theorem of Cs\"org\H{o} and Totik~\cite{CsorgoTotik}, prove almost-sure consistency of a windowed supremum when $T_n\to\infty$ and $\log(T_n)/n\to0$.  Our exact-integral $L^p$ model isolates a different statistical approximation; the finite bank is computable and provides an explicit coefficient/peak-hit/averaging error bracket without continuous global optimization.  We do not assert that the exact $L^p$ integral is easier to compute than the windowed supremum.  The present paper does not study Huber minimax testing.

Let $X^{(1)},\ldots,X^{(n)}$ be iid from $P$.  We use the joint and marginal empirical characteristic functions
\[
 \widehat\ph_n(t)=\frac1n\sum_{i=1}^ne^{it\cdot X^{(i)}},
 \qquad
 \widehat\ph_{n,j}(t_j)=\frac1n\sum_{i=1}^ne^{it_j\cdot X_j^{(i)}},
\]
and set
\[
 \widehat\Delta_n(t)
 =\widehat\ph_n(t)-\prod_{j=1}^d\widehat\ph_{n,j}(t_j).
\]
The joint and marginal empirical functions use the same sample; no independence between these terms is assumed in any proof.

\paragraph{The common question.}
The full supremum records the tallest characteristic-function defect,
but a finite sample can exhibit artificial high-frequency peaks.  We
therefore compare three ways to control what is observed: a deterministic
$L^p$ integral, a finite independent frequency bank, and a fixed Walsh
dictionary.  They keep different information.  In particular, an
$L^p$ norm compresses the distribution of defect heights, a bank may miss
a narrow peak, and a Walsh mask reveals only one signed coefficient.

\section{Population \texorpdfstring{$L^p(W)$}{L-p(W)} profiles}\label{sec:population}
The first regularization replaces the supremum by a family of exact integral norms.  This separates the deterministic approximation of a maximum from the sampling error of an empirical characteristic function.

\begin{theorem}[Population profile and entropy identity]\label{thm:profile}
Let $W$ be a probability measure on $\R^r$, and for $1\le p<\infty$ define
\[
 \DpW(P)=\left(\int|\Delta_P(t)|^p\,dW(t)\right)^{1/p}.
\]
Then the following hold.
\begin{enumerate}
\item If $1\le p\le q<\infty$, then
\[
 \DpW\le D_{q,W}\le\Dinf,
\]
and the usual log-convex interpolation inequality holds on the same probability space $(\R^r,W)$.
\item If $W$ has full support, then
\[
 \lim_{p\to\infty}\DpW=\Dinf,
 \qquad
 \DpW=0\iff P=\bigotimes_{j=1}^dP_j.
\]
\item Suppose $\DpW>0$ and put
\[
 M(p)=\int|\Delta_P|^p\,dW,
 \qquad
 \frac{dW_p}{dW}=\frac{|\Delta_P|^p}{M(p)}.
\]
For $p\ge1$,
\[
 \boxed{
 \frac{d}{dp}\log\DpW
 =\frac{\KL(W_p\Vert W)}{p^2}\ge0.}
\]
\item The sequence $M(k)$, $k=0,1,2,\ldots$, determines the distribution of $|\Delta_P(T)|$ for $T\sim W$, but not the phase or the location of the values in frequency space.
\end{enumerate}
\end{theorem}

\begin{proof}
The first assertion is the monotonicity and interpolation of $L^p$ norms on a probability space.  If $W$ has full support, continuity of $\Delta_P$ identifies its $W$-essential supremum with its ordinary supremum.  The $L^p$ norms therefore converge to $\Dinf$.  If one of them vanishes, continuity and full support imply $\Delta_P\equiv0$, and uniqueness of characteristic functions gives mutual independence.

For the derivative, differentiation under the integral is justified because $0\le|\Delta_P|\le C_d$ and $x^p|\log x|^k$ is bounded on every compact $p$-interval away from zero.  Thus
\[
 (\log M)'(p)=\E_{W_p}\log|\Delta_P|.
\]
Since $\log\DpW=p^{-1}\log M(p)$ and
\[
 \KL(W_p\Vert W)
 =p\E_{W_p}\log|\Delta_P|-\log M(p),
\]
the displayed identity follows.  Finally, $|\Delta_P(T)|$ is supported in the compact interval $[0,C_d]$.  Equality of all integer moments therefore gives equality against all polynomials and then all continuous functions.  Rearranging values by a $W$-measure-preserving map, or changing their phases, shows the stated information loss.
\end{proof}

\begin{remark}[What the profile does not recover]\label{rem:profile-loss}
The entire function $p\mapsto D_{p,W}$ determines the distribution of the random height $|\Delta_P(T)|$, not the frequency at which a height occurs.  It therefore cannot by itself reconstruct maximizers, Fourier phases, or the joint law.  The normalization of $W$ also matters: changing scale without the contragredient transformation of $W$ changes finite-$p$ values even though $\Dinf$ is invariant under a corresponding change of variables.
\end{remark}

\paragraph{Why bounded support alone does not solve estimation.}
A distribution can be supported in a fixed square and still encode an
arbitrarily large, effectively invisible matching between two finite
alphabets.  Each matched law has maximal characteristic-function
dependence, while a randomized mixture of the corresponding samples looks
almost independent until repeated alphabet symbols appear.  This is the
information-theoretic obstruction behind the next theorem; it is distinct
from the known pointwise consistency achieved by restricting the frequency
window.

\begin{theorem}[No uniform estimation of the unrestricted CF supremum]\label{thm:nonuniform-impossibility}
Let $\mathcal P$ be the class of all probability laws on $[0,1]^2$,
without a regularity or a bound on the number of support points.
For any $n\ge1$, any possibly randomized estimator $\widehat D_n$
based on $n$ iid observations, and every integer $k\ge2$,
\[
 \boxed{\sup_{P\in\mathcal P}
  \Pr_P\left\{\bigl|\widehat D_n-D_\infty(P)\bigr|\ge\tfrac12\right\}
 \ge\frac12\left(1-\frac{n^2}{k}\right).}
\]
Thus the left-hand side is at least $1/2$ for every $n$.
In particular, no estimator is uniformly consistent for
$D_\infty$ on this bounded-support class.  This does not contradict
pointwise consistency under regularization (including growing windows).
\end{theorem}
\begin{proof}
Choose $x_1,\ldots,x_k$ and $y_1,\ldots,y_k$ in $(0,1)$ so that
each collection is linearly independent over $\mathbb Q$.
Write $Q$ for the product of the two uniform $k$-point marginals;
then $D_\infty(Q)=0$. For a permutation $\sigma\in\mathfrak S_k$,
let $P_\sigma$ be uniform on the $k$ matched pairs
$(x_i,y_{\sigma(i)})$. By Kronecker approximation the two scalar
frequencies can approximate any prescribed phases at these atoms.
Choose, along the matched pairs, the $k$-th roots of unity and their
complex conjugates.  Their individual means vanish and all their
products equal one. Since $C_2=1$,
\[
 D_\infty(P_\sigma)=1\quad\text{for every }\sigma.
\]
Let $\overline P_n=k!^{-1}\sum_{\sigma\in\mathfrak S_k}
P_\sigma^{\otimes n}$. Under $Q^{\otimes n}$ write each draw by
independent row and column indices $(I_j,J_j)\in[k]^2$.
Under $\overline P_n$ draw iid $I_j$ and use one uniformly random
permutation to set $J_j=\sigma(I_j)$.
On the event that $I_1,\ldots,I_n$ and $J_1,\ldots,J_n$ are each
distinct, the conditional joint distributions of the index arrays
coincide: both are uniform on ordered pairs of injections.
The event has $Q^{\otimes n}$-probability at least
$1-n(n-1)/k$ by a union bound.  Coupling the two laws on this
event gives
\[
 \TV(\overline P_n,Q^{\otimes n})\le n(n-1)/k\le n^2/k.
\]
Apply the classical mixture-versus-null testing inequality~\cite[Section~2.7.4]{Tsybakov} to
$\boldsymbol1\{\widehat D_n>1/2\}$: the null has target zero,
whereas each component of the mixture has target one. The average
of its null and alternative error probabilities is at least
$\tfrac12(1-\TV(\overline P_n,Q^{\otimes n}))$.
Each error event implies estimation error at least $1/2$.
Taking the supremum and then letting $k\to\infty$ proves the claim.
\end{proof}

\begin{remark}[Relation to classical impossibility theory]
The testing inequality and the randomization-over-alternatives device are classical. The broader principle that irregular or discontinuous functionals may not admit uniform inference is developed in the literature on nonparametric impossibility~\cite{BahadurSavage,Donoho1988}. What is specific here is that every rationally independent finite matching has $D_\infty=1$, while the mixture of these matched laws becomes indistinguishable from independence with too few observations. This theorem is not presented as a new general impossibility principle, and global novelty of the CF-specific example remains to be established.
\end{remark}

\section{Exact-integral empirical estimation}\label{sec:exact-integral}
We next keep $W$ fixed and assume that the integral defining the empirical norm can be evaluated exactly.  This is an idealized observation model, but it isolates the statistical part of the problem without moment assumptions on $X$.

\begin{theorem}[Finite-$p$ error and growing-$p$ strong consistency]\label{thm:exact-integral}
Let $W$ be a fixed probability measure independent of the data, and put
\[
 \widehat D_{p,W}=\|\widehat\Delta_n\|_{L^p(W)}.
\]
For every $p\ge2$,
\[
 \boxed{
 \left(\E\|\widehat\Delta_n-\Delta_P\|_{L^p(W)}^p\right)^{1/p}
 \le
 \frac{2(d+1)[4\Gamma(1+p/2)]^{1/p}}{\sqrt n}.}
\]
Consequently the same bound controls
$\left(\E|\widehat D_{p,W}-D_{p,W}|^p\right)^{1/p}$.

If, in addition, $W$ has full support and
\[
 p_n\to\infty,
 \qquad
 p_n=o(n),
\]
then
\[
 \boxed{\widehat D_{p_n,W}\longrightarrow\Dinf(P)
 \quad\text{almost surely}.}
\]
\end{theorem}

\begin{proof}
For one empirical characteristic function let
\[
 Z_n(t)=\frac1n\sum_{i=1}^n
 \left(e^{it\cdot X^{(i)}}-\E e^{it\cdot X}\right).
\]
Applying Hoeffding's inequality~\cite{Hoeffding} separately to the real and imaginary parts gives
\[
 \Pr\{|Z_n(t)|>u\}\le4e^{-nu^2/4}.
\]
Integration of this tail yields
\[
 \E|Z_n(t)|^p
 \le4\Gamma(1+p/2)(4/n)^{p/2}.
\]
The telescoping identity for a difference of products and the unit bounds on characteristic functions give pointwise
\[
 |\widehat\Delta_n-\Delta_P|
 \le |Z_{n,\mathrm{joint}}|+
 \sum_{j=1}^d|Z_{n,j}|.
\]
Minkowski's inequality on the product of sample space and $(\R^r,W)$ proves the first display.  The reverse triangle inequality for $L^p$ norms gives the assertion for $\widehat D_{p,W}$.

Fix $\epsilon>0$.  Markov's inequality and the preceding moment estimate imply, for all large $n$,
\[
 \Pr\{ |\widehat D_{p_n,W}-D_{p_n,W}|>\epsilon\}
 \le
 \left[
 \frac{4(d+1)}\epsilon\sqrt{\frac{p_n}{n}}
 \right]^{p_n}.
\]
These probabilities are summable.  If $p_n\le\sqrt n$, the bracket is eventually at most $n^{-1/8}$ and $p_n$ is eventually at least $24$, giving an $n^{-3}$ bound.  If $p_n>\sqrt n$, the condition $p_n=o(n)$ makes the bracket eventually at most $1/2$, and the probability is at most $2^{-\sqrt n}$.  Borel--Cantelli, first on rational $\epsilon>0$, shows that the empirical norm error converges to zero almost surely.  Theorem~\ref{thm:profile} gives $D_{p_n,W}\to\Dinf$.
\end{proof}

\paragraph{Why near-peak mass governs the bias.}
An $L^p(W)$ norm cannot approximate the full supremum rapidly if the region
near the supremum has negligible $W$-mass.  The relevant quantity is
therefore not only the peak height but the mass of its near-level set.
Bounding this mass turns approximation bias into an explicit term, which
can then be balanced against empirical fluctuation.

\begin{proposition}[Peak-mass bias and an exact-integral rate]\label{prop:lp-bias-rate}
For $0<\epsilon<D_\infty(P)$ and $p\ge1$, assume
$a=a_P(\epsilon)=W\{t:|\Delta_P(t)|\ge D_\infty(P)-\epsilon\}>0$ (as holds for a full-support $W$ by continuity). Then
\[
 0\le D_\infty(P)-D_{p,W}(P)
 \le \epsilon+\frac{D_\infty(P)}p\log\frac1a.
\]
If $a_P(\epsilon)\ge b\epsilon^\kappa$ for all sufficiently
small $\epsilon>0$, with $b,\kappa>0$, then choosing
$p_n\asymp n^{1/3}(\log n)^{2/3}$ gives
\[
 \E\bigl|\widehat D_{p_n,W}-D_\infty(P)\bigr|
 =O\bigl(n^{-1/3}(\log n)^{1/3}\bigr).
\]
This is a sufficient bound from the existing moment method,
not a minimax optimality statement.
\end{proposition}
\begin{proof}
The near-peak event has $W$-mass $a$, so
$D_{p,W}\ge(D_\infty-\epsilon)a^{1/p}$.
Using $1-e^{-x}\le x$ gives the first inequality.
Under the polynomial peak-mass condition choose $\epsilon=1/p$;
then the deterministic bias is $O((\log p)/p)$.
Theorem~\ref{thm:exact-integral} and Jensen's inequality give an
expected empirical norm error $O(\sqrt{p/n})$.
Balance the two terms at the displayed order of $p_n$.
\end{proof}

\paragraph{Why the regularization must not disappear too quickly.}
For each fixed generic sample with two scalar blocks and $n\ge2$,
raising $p$ to infinity restores the unrestricted empirical supremum
that caused the problem in the first place. The two-block construction
below works for odd and even sample sizes.  A diagonal choice of excessively large $p_n$ converts this
finite-sample fact into an inconsistency example.  The construction shows
that unrestricted growth is unsafe; it does not establish necessity of
our sufficient rate $p_n=o(n)$.

\begin{proposition}[Too-fast exact-integral regularization can fail]\label{prop:fast-p-failure}
For two scalar blocks and any fixed full-support probability measure
$W$ on $\R^2$, there exist one clean independent law with absolutely
continuous marginals and a deterministic sequence $p_n\to\infty$
for which $\widehat D_{p_n,W}\to 1$ almost surely as $n\to\infty$.
Yet $D_\infty(P)=0$. This inconsistency holds along \emph{all}
$n\ge2$, not only the even subsequence.
It does not assert that the sufficient condition $p_n=o(n)$ is necessary.
\end{proposition}
\begin{proof}
Take any independent law with absolutely continuous scalar marginals,
for instance two independent uniforms on $[0,1]$.
For every fixed $n\ge2$, almost surely each scalar coordinate sample
is rationally independent. Kronecker approximation therefore permits
arbitrary prescribed feature phases along the $n$ observed rows,
separately for the two blocks. Choose the $n$-th roots of unity
$u_j=e^{2\pi i j/n}$ for the first block and their conjugates
$v_j=\overline{u_j}$ for the second, $0\le j<n$. Then
$\frac1n\sum_j u_j=\frac1n\sum_jv_j=0$ and
$\frac1n\sum_j u_jv_j=1$. Indeed, Cauchy--Schwarz for the empirical measure gives
$|\widehat\Delta_n(t)|\le\sqrt{(1-|\overline U|^2)(1-|\overline V|^2)}\le1$.
Together with the phase construction this gives
$\sup_t|\widehat\Delta_n(t)|=1$ almost surely.
This argument depends only on Kronecker approximation and the
population two-block bound; it does not use a theorem from P11.

For fixed sample size $n$, the empirical defect is continuous in
frequency and a full-support $W$ makes its essential supremum equal
its ordinary supremum. Thus $\widehat D_{p,W}\to1$ almost surely
as $p\to\infty$. Choose a deterministic increasing sequence
$p_n\ge n$ so large that
$\Pr\{\widehat D_{p_n,W}<1-1/n\}\le n^{-2}$.
Borel--Cantelli yields $\widehat D_{p_n,W}\to1$ almost surely,
whereas independence gives $D_\infty(P)=0$.
\end{proof}

\begin{remark}[Exact integral versus numerical integration]\label{rem:quadrature}
Theorem~\ref{thm:exact-integral} does not hide a quadrature theorem.  If the $W$-integral is numerically approximated, the quadrature error must be added.  Likewise, estimated whitening or standardization changes the frequency law and requires a separate argument.  The theorem needs no moments of $X$ precisely because $W$ is fixed and characteristic functions are bounded.
\end{remark}

\section{Independent random frequency banks}\label{sec:bank}
The exact integral may be unavailable.  We now draw a bank of frequencies independently of the data and estimate the same extremal value from finitely many coefficients.

Let $T_1,\ldots,T_K$ be iid from $W$, independent of the sample, and for $1\le p<\infty$ define
\[
 \widehat D_{p,K}
 =\left(\frac1K\sum_{k=1}^K
 |\widehat\Delta_n(T_k)|^p\right)^{1/p},
 \qquad
 \widehat D_{\infty,K}
 =\max_{k\le K}|\widehat\Delta_n(T_k)|.
\]
For $\epsilon>0$ write
\[
 a_P(\epsilon)=
 W\{t:|\Delta_P(t)|\ge\Dinf(P)-\epsilon\}.
\]

\begin{theorem}[Finite-bank bracket and growing-bank consistency]\label{thm:bank}
For $0<\alpha<1$, set
\[
 e_{n,K}(\alpha)
 =2(d+1)
 \sqrt{\frac{\log(4(d+1)K/\alpha)}{n}}.
\]
Then, with probability at least $1-\alpha$,
\[
 \max_{k\le K}
 |\widehat\Delta_n(T_k)-\Delta_P(T_k)|
 \le e_{n,K}(\alpha).
\]
If $a_P(\epsilon)>0$, then with probability at least
$1-\alpha-e^{-Ka_P(\epsilon)}$,
\[
 \boxed{
 K^{-1/p}\bigl(\Dinf-\epsilon-e_{n,K}(\alpha)\bigr)_+
 \le \widehat D_{p,K}
 \le \Dinf+e_{n,K}(\alpha).}
\]
Consequently,
\[
 \widehat D_{p,K}-e_{n,K}(\alpha)
 \le\Dinf
 \le
 \widehat D_{p,K}+
 \epsilon+e_{n,K}(\alpha)+
 \frac{C_d\log K}{p}.
\]
For $p=\infty$, the final averaging term is zero.

Now let one infinite iid sequence $(T_k)_{k\ge1}$ be independent of all samples.  If
\[
 K_n\to\infty,
 \qquad
 \log K_n=o(n),
 \qquad
 \frac{p_n}{\log K_n}\to\infty,
\]
then, for every full-support $W$,
\[
 \boxed{\widehat D_{p_n,K_n}\longrightarrow\Dinf(P)
 \quad\text{almost surely}.}
\]
The same conclusion holds for the bank maximum
$\widehat D_{\infty,K_n}$.
\end{theorem}

\begin{proof}
For a fixed frequency and any one of the joint or marginal characteristic functions, the real--imaginary Hoeffding argument used in Theorem~\ref{thm:exact-integral} gives
\[
 \Pr\{ |\widehat\ph(t)-\ph(t)|>u\}
 \le4e^{-nu^2/4}.
\]
Choose $u=2\sqrt{\log(4(d+1)K/\alpha)/n}$, take a union bound over $K(d+1)$ coefficients, and use the product telescoping inequality.  This proves the common coefficient event.

The probability that no bank point enters the $\epsilon$-near-peak set is at most
$(1-a_P(\epsilon))^K\le e^{-Ka_P(\epsilon)}$.  On the complementary event, one true coefficient is at least $\Dinf-\epsilon$ and its empirical value is at least $\Dinf-\epsilon-e_{n,K}$.  The elementary finite-vector inequalities
\[
 K^{-1/p}\|z\|_\infty
 \le K^{-1/p}\|z\|_p
 \le\|z\|_\infty
\]
give the multiplicative display.  Since both the population and empirical defects are at most the universal constant $C_d$, the inequality
$1-e^{-x}\le x$ yields the additive form.

For strong consistency, the union bound at every fixed error level is summable because $\log K_n=o(n)$.  Therefore the maximum empirical coefficient error tends to zero almost surely.  Since $W$ has full support, every open near-peak set has positive mass.  Applied to the countable sequence of levels $1/j$, the infinite iid frequency sequence hits every such set, so
\[
 \max_{k\le K_n}|\Delta_P(T_k)|\longrightarrow\Dinf
 \quad\text{almost surely}.
\]
Finally $K_n^{-1/p_n}\to1$, which sandwiches the empirical $L^{p_n}$ bank norm between its maximum times a factor tending to one and the maximum itself.
\end{proof}

\begin{corollary}[Rates from local peak geometry]\label{cor:peak-rate}
Suppose the maximum is attained at $t_*$ and, for some $L,\gamma,r_0>0$,
\[
 \Dinf-|\Delta_P(t)|
 \le L\|t-t_*\|^\gamma
 \qquad(\|t-t_*\|\le r_0).
\]
Assume that $W$ has a Lebesgue density bounded below by $w_0>0$ on that ball.  Then, for
$0<\epsilon\le Lr_0^\gamma$,
\[
 a_P(\epsilon)
 \ge b\epsilon^\kappa,
 \qquad
 \kappa=\frac r\gamma,
 \qquad
 b=w_0\vol(B_r(1))L^{-r/\gamma}.
\]
Consequently Theorem~\ref{thm:bank} gives, with confidence at least $1-\alpha-\beta$, an explicit error bound
\[
 \left(\frac{\log(1/\beta)}{bK}\right)^{1/\kappa}
 +e_{n,K}(\alpha)+\frac{C_d\log K}{p}
\]
whenever the first term lies in the local range.  For fixed geometry,
$K_n\asymp n^{\kappa/2}$ and
$p_n\asymp\sqrt{n\log n}$ give the sufficient rate
$O(\sqrt{\log n/n})$.
\end{corollary}

\begin{proof}
The ball of radius $(\epsilon/L)^{1/\gamma}$ around $t_*$ is contained in the near-peak set, which gives the mass bound.  Choose $K$ so that $Ka_P(\epsilon)\ge\log(1/\beta)$ and apply Theorem~\ref{thm:bank}.  The displayed design balances the peak-miss term at order $n^{-1/2}$ and leaves the coefficient and $L^p$ averaging terms at order $\sqrt{\log n/n}$.
\end{proof}

\paragraph{Interpreting the rate.}
The frequency bank has a sampling term of approximately root-$n$ size and
a separate peak-hitting term.  A two-point family of correlated signs
already forces root-$n$ sampling error, so only the logarithmic factor and
the conditions on the peak can potentially be improved within this
framework.

\begin{proposition}[Parametric minimax lower bound]\label{prop:parametric-lb}
There exist universal positive constants $c_0,c_1$ such that every
estimator $\widehat D_n$ based on $n$ iid observations satisfies
\[
 \sup_{P\text{ on }\{-1,1\}^2}
 \Pr_P\bigl\{|\widehat D_n-D_\infty(P)|\ge c_0 n^{-1/2}\bigr\}
 \ge c_1.
\]
Thus the $n^{-1/2}$ part of the bank error rate cannot be improved
uniformly, apart from logarithmic factors and additional assumptions.
\end{proposition}
\begin{proof}
Use correlated Rademacher laws
$P_\rho(x,y)=\frac14(1+\rho xy)$, for which
$D_\infty(P_\rho)=|\rho|$. At $\rho=0$ and
$\rho=h/\sqrt n$ for a sufficiently small fixed $h>0$,
\[
 \chi^2(P_{h/\sqrt n}^{\otimes n},P_0^{\otimes n})
 =(1+h^2/n)^n-1\le e^{h^2}-1.
\]
With $h=1$ (allowed for every $n\ge1$), the bound
$\TV(P_{1/\sqrt n}^{\otimes n},P_0^{\otimes n})\le\frac12\sqrt{e-1}$
provides an explicit choice $c_0=1/2$ and
$c_1=\frac12(1-\frac12\sqrt{e-1})>0$ by the two-point
testing inequality. This is a minimax lower bound for the estimation
problem over any model containing these two alternatives; it does not
assert a pointwise lower bound for every $P$ or a lower bound on a
specific bank procedure.
\end{proof}

\begin{remark}[No universal practical rate]\label{rem:no-universal-rate}
Full support guarantees $a_P(\epsilon)>0$, but not a useful lower bound uniform over all distributions.  A scale change can move a maximizer into a region of arbitrarily small $W$-density while leaving $\Dinf$ unchanged.  A distribution-free rate therefore requires either a structural peak condition, independently learned frequencies, or a separate uniform empirical-process argument.  Choosing $W$ from the same data without sample splitting is not covered here.
\end{remark}

\section{Gaussian near-peak geometry}\label{sec:gaussian}
The Gaussian example makes the peak-mass exponent explicit.  The value and contact set are taken from the companion tomography paper~\cite{CFSpectomo}; here we prove the tubular asymptotic needed for random-bank estimation.

For a centred Gaussian, let $A$ be its joint positive-definite covariance and $B$ its block-diagonal marginal covariance.  The original frequency is $t$, and the whitened frequency is $x=B^{1/2}t$; thus $F_C(x)=|\Delta_P(t)|$ when $C=B^{-1/2}AB^{-1/2}$.  The fixed frequency law $W(dx)=w(x)\,dx$ below is specified in these $x$-coordinates.  If the sampling law in $t$-coordinates has density $g$, its corresponding whitened density is $w(x)=|\det B^{-1/2}|\,g(B^{-1/2}x)$.  Assume $A\ne B$ and define
\[
 F_C(x)=\left|e^{-x^TCx/2}-e^{-\|x\|^2/2}\right|.
\]
For an active extreme eigenvalue $q\ne1$, let $E_q$ be its eigenspace, $k_q=\dim E_q$, and
\[
 s_q=\frac{\log q}{q-1},
 \qquad
 K_q=\sqrt{2s_q}\,(E_q\cap S^{r-1}),
 \qquad
 m_q=r-k_q+1.
\]
The active eigenvalues are those satisfying
$|\log q|=\|\log C\|_{\mathrm{op}}$.

\begin{theorem}[Gaussian Morse--Bott near-peak tube]\label{thm:gaussian-tube}
Let $W(dx)=w(x)\,dx$, where $w$ is continuous in a neighbourhood of an active component $K_q$.  There is a tubular neighbourhood $U_q$ such that, as $\eta\downarrow0$,
\[
 \boxed{
 W\{x\in U_q:F_C(x)\ge\Dinf-\eta\}
 =C_q(w)\eta^{m_q/2}+o(\eta^{m_q/2}),}
\]
where
\[
 C_q(w)
 =\vol(B_{m_q}(1))2^{m_q/2}
 \int_{K_q}
 \frac{w(x)}{\sqrt{\det H_{N,q}}}
 \,d\vol_{K_q}(x)
\]
and
\[
 \boxed{
 \det H_{N,q}
 =2|q-1|s_qe^{-m_qs_q}
 \prod_{\lambda\ne q}
 \left|1-\frac\lambda q\right|.}
\]
The product runs over \emph{all eigenvalues distinct from $q$}, with multiplicity, including any other active extreme eigenvalue.  If both extreme branches are active, the componentwise contributions add; the component with larger eigenspace dimension gives the dominant exponent, and equal exponents give a sum of leading constants.
\end{theorem}

\begin{proof}
The companion Gaussian theorem gives
\[
 \Dinf=h(q)=|q-1|q^{-q/(q-1)}
\]
and the contact component $K_q$.  Fix $u\in E_q\cap S^{r-1}$ and write a point in a normal chart as
\[
 x=(\sqrt{2s_q}+\rho)u+v,
 \qquad v\in E_q^\perp.
\]
Tangential changes of $u$ remain on $K_q$.  Along the radial variable, the scalar function
$|e^{-qs}-e^{-s}|$ has its unique maximum at $s=s_q$ and its deficit Hessian equals
\[
 2|q-1|s_qe^{-s_q}.
\]
If $v$ lies in an eigendirection with eigenvalue $\lambda\ne q$, direct second-order expansion of the two exponentials gives the normal deficit eigenvalue
\[
 e^{-s_q}\left|1-\frac\lambda q\right|.
\]
Hence, uniformly along the compact contact component,
\[
 \Dinf-F_C(x)
 =\frac12\langle H_{N,q}(\rho,v),(\rho,v)\rangle
 +O(\|(\rho,v)\|^3),
\]
with positive definite $H_{N,q}$ and the stated determinant.

Use tubular coordinates around $K_q$, scale the $m_q$ normal coordinates by $\sqrt\eta$, and apply dominated convergence.  The limiting normal set is the ellipsoid
$\{z:\langle H_{N,q}z,z\rangle\le2\}$, whose volume is
$\vol(B_{m_q}(1))2^{m_q/2}/\sqrt{\det H_{N,q}}$.  Integration over the contact manifold proves the formula.  Distinct active components are compact and disjoint, so their asymptotic masses add.
\end{proof}

\begin{remark}[Sampling exponent]\label{rem:gaussian-exponent}
The Gaussian random-bank hit complexity at tolerance $\eta$ is therefore of order
$\eta^{-m_*/2}$ up to logarithmic confidence factors, where $m_*$ is the smallest normal dimension among active components.  This is a geometric calibration, not a universal minimax rate.  A fixed frequency law must also have positive density on the active component.
\end{remark}

\paragraph{The geometric origin of the Gaussian design.}
Near a nondegenerate Gaussian contact manifold, the loss from the maximum
is quadratic in the normal directions.  An $\epsilon$-near-peak tube
therefore has mass proportional to a power of $\epsilon$ determined by
its normal codimension.  The bank size below is just the inverse of that
near-peak mass at the desired statistical accuracy, not a new arbitrary
numerical threshold.

\begin{corollary}[Gaussian bank size from the active tube dimension]\label{cor:gaussian-bank-rate}
Assume the Gaussian setting of Theorem~\ref{thm:gaussian-tube} and
that $W$ has a continuous strictly positive density along at least
one dominant active component with normal dimension $m_*$. Then
$a_P(\epsilon)\ge c\epsilon^{m_*/2}$ for sufficiently small
$\epsilon>0$. For $K_n\asymp n^{m_*/4}$, the bank maximum
$\widehat D_{\infty,K_n}$ has, at any fixed confidence level,
error $O(\sqrt{\log n/n})$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:gaussian-tube} provides the peak-mass bound.
Take $\epsilon\asymp K_n^{-2/m_*}$ so that the probability of
missing the near-peak region is uniformly small at the chosen
confidence level, and apply Theorem~\ref{thm:bank} with $p=\infty$.
The coefficient-estimation error is $O(\sqrt{\log K_n/n})$.
A continuous positive density in the original frequency $t$
coordinates remains positive after the invertible linear change
$t\mapsto x$ used in the normal-tube coordinates of Section~5;
the Jacobian factor is finite and nonzero near each active component.
\end{proof}

\section{Finite Walsh confidence calibration}\label{sec:walsh}
We now turn to a finite Fourier model of dependence in which the entire coefficient dictionary can be covered simultaneously.  In the parity family of Section~\ref{sec:parity}, the extremal CF functional itself equals the absolute full-parity coefficient.  Walsh calibration studies the more general problem of learning finite Fourier coefficients and functionals of them; unlike the preceding continuous-frequency estimators, it is not a second estimator of an arbitrary $D_\infty$.  We treat it as a separate finite spectral application rather than identifying the two observation models.  Let $Y\in G=\F_2^m$, $M=2^m$, and let $S\in\{-1,1\}$ be balanced.  Put
\[
 r_y=\Pr(Y=y),
 \qquad
 w_y=\Pr(S=1,Y=y)-\Pr(S=-1,Y=y),
\]
\[
 c_a=\E[S(-1)^{a\cdot Y}]=(Hw)_a,
 \qquad H_{ay}=(-1)^{a\cdot y}.
\]
Then $c_0=0$, $w=Hc/M$, and the optimal one-observation guessing probability is
\[
 G=\frac12+\frac12\|w\|_1
 =\frac12+\frac{\|Hc\|_1}{2M}.
\]
The deterministic Walsh constants used below are proved in the companion finite-compression paper~\cite{CFWalsh}.

\begin{theorem}[Simultaneous Walsh calibration and exact envelopes]\label{thm:walsh-calibration}
Let $(S_i,Y_i)$, $i=1,\ldots,n$, be iid from the preceding balanced-secret model, and suppose the complete non-DC mask dictionary is fixed before the data are observed.  Put
\[
 \widehat c_a=\frac1n\sum_{i=1}^nS_i(-1)^{a\cdot Y_i},
 \qquad
 e_n=\sqrt{\frac2n\log\frac{2(M-1)}{\alpha_s}}.
\]
Then, with probability at least $1-\alpha_s$, all non-DC coefficients satisfy
$|\widehat c_a-c_a|\le e_n$ simultaneously.  Put
\[
 b_a=\min\{1,|\widehat c_a|+e_n\}
 \quad(a\ne0),\qquad b_0=0.
\]
On the same event, for every predetermined family of valid deterministic constants $\Lambda_{m,p}$ from~\cite{CFWalsh},
\[
 \boxed{
 G\le\frac12+
 \min\left\{\frac12,
 \inf_p\Lambda_{m,p}
 \left(M^{-1}\sum_ab_a^p\right)^{1/p}
 \right\},}
\]
with the maximum norm at $p=\infty$.  The exponent $p$ may be selected after the covered coefficient table has been observed without a new statistical correction.

Let $\ell_a\le c_a\le u_a$ be any simultaneous intervals with $\ell_0=u_0=0$ (hence $c_0=0$), and write
$t=(\ell+u)/2$, $\rho=(u-\ell)/2$.  The exact relaxed signed-box envelope is
\[
 \boxed{
 \max_{c\in[\ell,u],\ c_0=0}
 \frac{\|Hc\|_1}{2M}
 =\frac1{2M}
 \max_{\epsilon\in\{\pm1\}^M}
 \bigl(\langle H\epsilon,t\rangle+
 \langle|H\epsilon|,\rho\rangle\bigr).}
\]
If the true marginal $r$ of $Y$ is known, the exact envelope over genuine balanced-secret channels is
\[
 \boxed{
 G_{\mathrm{feas}}
 =\frac12+\frac12
 \max_{\epsilon\in\{\pm1\}^M}
 \max_{\substack{\1^Tw=0,\ |w|\le r\\
 \ell\le Hw\le u}}
 \epsilon^Tw.}
\]
No polynomial-time claim is made for the outer maximization.

For arbitrary iid pairs $(S,Y)$ with binary $S$, not necessarily balanced, write the optimal guessing probability as $G=\sum_y\max\{\Pr(S=1,Y=y),\Pr(S=-1,Y=y)\}$.  This reduces to $1/2+\|w\|_1/2$ in the balanced case above.  For such arbitrary iid pairs with finite $Y$, define
\[
 \widehat G_{\mathrm{tab}}
 =\frac1n\sum_y\max(n_{+,y},n_{-,y}).
\]
Then
\[
 \boxed{
 \Pr\left\{G\le\min\bigl(1,\widehat G_{\mathrm{tab}}+
 \sqrt{\log(1/\alpha_h)/(2n)}\bigr)\right\}\ge1-\alpha_h.}
\]
This table bound and the simultaneous spectral bound may be combined by a union bound.
\end{theorem}

\begin{proof}
Each variable $S_i(-1)^{a\cdot Y_i}$ lies in $[-1,1]$.  Hoeffding's inequality and a union bound over $M-1$ masks give the common confidence event.  The conditional laws of $Y$ given $S=\pm1$ are $r\pm w$, so their difference has Walsh transform $2c$.  Hence
\[
 G-\frac12=\frac12\TV(r+w,r-w)
 \le\Lambda_{m,p}
 \left(M^{-1}\sum_a|c_a|^p\right)^{1/p}.
\]
On the confidence event $|c_a|\le b_a$ simultaneously, so every deterministic norm conversion is a function of the same covered table and post-hoc choice among them introduces no additional failure event.

For the signed box, use $\|Hc\|_1=\max_{\epsilon\in\{\pm1\}^M}\epsilon^THc$.  Maximization of the resulting linear functional over a box gives
\[
 \max_{c\in[\ell,u]}(H\epsilon)^Tc
 =\langle H\epsilon,t\rangle+
 \langle|H\epsilon|,\rho\rangle.
\]
If the marginal $r$ is fixed, every balanced-secret channel has the unique form
$\Pr(S=s,Y=y)=(r_y+sw_y)/2$ with $\1^Tw=0$ and $|w|\le r$; the coefficient restrictions are exactly $\ell\le Hw\le u$.  This proves the feasible formula.

For the table estimator, the map from empirical cell frequencies to
$\sum_y\max(p_{+,y},p_{-,y})$ is convex, so
$\E\widehat G_{\mathrm{tab}}\ge G$.  Replacing one row changes the unnormalized sum of maxima by at most one: deleting a cell count cannot increase the sum, and adding the new count cannot decrease it.  McDiarmid's lower-tail inequality~\cite{McDiarmid} gives the stated bound.
\end{proof}

\begin{proposition}[Phase and missing-mask information limits]\label{prop:walsh-limits}
The following statements hold.
\begin{enumerate}
\item For $m=1,2$, the full vector of coefficient magnitudes $(|c_a|)$ determines $G$.  For every $m\ge3$, there are two balanced-secret channels with the same marginal law of $Y$ and the same coordinatewise magnitudes $|c_a|$, but different guessing probabilities.  At $m=3$ one may take values $23/32$ and $25/32$, with the spectra differing in the sign of exactly one nonzero coefficient.
\item If any nonzero Walsh mask is omitted, then even exact zero values on all observed masks and an exactly known uniform marginal of $Y$ are compatible both with independence, where $G=1/2$, and with a deterministic secret, where $G=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $m=1$ the only nonzero coefficient determines $\|w\|_1$.  For $m=2$, translations of $Y$ and a common sign generate all sign patterns on the three nonzero Walsh coefficients, and these operations preserve $\|w\|_1$.

For $m=3$, fix $\gamma=1/4$ and a nonzero mask $e$.  Let $c^A_a=\gamma$ for every $a\ne0$, while $c^B_e=-\gamma$ and $c^B_a=\gamma$ for all other nonzero $a$.  Walsh inversion gives
\[
 w^A_y=\begin{cases}7/32,&y=0,\\-1/32,&y\ne0,
 \end{cases}
\]
and
\[
 w^B_y=\begin{cases}
 5/32,&y=0,\\
 -3/32,&y\ne0,\ e\cdot y=0,\\
 1/32,&e\cdot y=1.
 \end{cases}
\]
Both are compatible with the common marginal
\[
 r_y=\begin{cases}
 17/64,&y=0,\\
 9/64,&y\ne0,\ e\cdot y=0,\\
 5/64,&e\cdot y=1.
 \end{cases}
\]
Their $\ell^1$ norms are $7/16$ and $9/16$, proving the claimed guessing probabilities.  Independent uniform extra bits extend the construction to every $m>3$.

For the missing-mask statement, let $b$ be an unobserved nonzero mask.  Under an independent balanced secret all coefficients vanish.  Under the alternative $Y$ is uniform and $S=(-1)^{b\cdot Y}$; then $c_a=\1_{a=b}$, so every observed coefficient still vanishes while the secret is determined by $Y$.
\end{proof}

\section{Exact recovery of a rational parity parameter}\label{sec:parity}
The final result separates deterministic coefficient access from iid sample complexity.  The model is intentionally narrow: every complete sample vector is observed.  The range $|\theta|\le1/2$ keeps both Bernoulli success probabilities bounded away from $0$ and $1$, enabling the stated uniform KL bound; it also contains the two adjacent rational alternatives $1/B$ and $1/(B-1)$ for every $B\ge3$.

\begin{theorem}[Sharp-order rational parity resolution]\label{thm:rational-parity}
Let
\[
 P_\theta(x)=2^{-d}\left(1+\theta\prod_{j=1}^dx_j\right),
 \qquad x\in\{-1,1\}^d,
 \qquad |\theta|\le\frac12.
\]
All proper marginal laws are uniform and independent of $\theta$, while the full Walsh coefficient equals $\theta$ and $\Dinf(P_\theta)=|\theta|$.

Suppose $\theta$ is rational with reduced denominator at most $B\ge3$, and let
\[
 \mathrm{sep}_B=\frac1{B(B-1)}.
\]
There is an estimator recovering the exact signed parameter with error probability at most $\eta$ whenever
\[
 \boxed{n\ge8\mathrm{sep}_B^{-2}\log(2/\eta).}
\]
Conversely, every estimator with error probability at most $\eta<1/4$ uniformly over the parameter class must satisfy
\[
 \boxed{n\ge\frac34\mathrm{sep}_B^{-2}\log\frac1{4\eta}.}
\]
Hence the exact-recovery sample complexity is
$\Theta(B^4\log(1/\eta))$.  The bound does not include the cost of acquiring the $d$ coordinates of each complete vector.
\end{theorem}

\begin{proof}
The statistic $Y=\prod_jX_j$ is sufficient for $\theta$ and satisfies
$\Pr_\theta(Y=1)=(1+\theta)/2$.  Distinct rationals of denominator at most $B$ are separated by at least $\mathrm{sep}_B$, with equality for $1/B$ and $1/(B-1)$.  Hoeffding's inequality gives
\[
 \Pr_\theta\{ |\overline Y-\theta|\ge\mathrm{sep}_B/2\}
 \le2e^{-n\mathrm{sep}_B^2/8}.
\]
Rounding to the unique admissible rational proves the upper bound.

For the lower bound use $\theta_0=1/B$ and $\theta_1=1/(B-1)$.  The one-sample Bernoulli KL divergence is at most
\[
 \frac{(\theta_1-\theta_0)^2}{1-\theta_1^2}
 \le\frac43\mathrm{sep}_B^2.
\]
The standard two-point testing reduction~\cite{Tsybakov}, combined with Bretagnolle--Huber, gives for the two testing errors
\[
 e_0+e_1\ge\frac12e^{-n\KL(P_{\theta_0}\Vert P_{\theta_1})}.
\]
If both are at most $\eta$, the necessary bound follows.

Summing over any proper subset of coordinates eliminates the parity term, which proves the marginal blindness.  The joint characteristic function is
\[
 \prod_j\cos t_j+\theta i^d\prod_j\sin t_j,
\]
so its factorization defect has supremum $|\theta|$.
\end{proof}

\section{Scope, companion interfaces, and open problems}\label{sec:scope}
The paper separates three layers that are often conflated.

\begin{enumerate}
\item The exact-integral estimator is statistically simple but may require unavailable numerical integration.
\item A random bank is computable, but its error contains an unavoidable peak-hit term.  Large $p$ reduces averaging loss; it cannot create a frequency absent from the bank.
\item A finite Walsh dictionary supports simultaneous confidence statements only for masks fixed before the data are observed.  Deterministic code distance and iid recovery probability remain different quantities.
\end{enumerate}

Fixed-window testing and row-replacement bounds belong to the companion testing paper~\cite{CFStatistics}, but neither bound is used as a proof dependency here. The two-block empirical saturation used in Proposition~\ref{prop:fast-p-failure} is proved within the present article.  Sharp deterministic Walsh constants and the known-orbit code theorem are proved in the companion finite-compression paper~\cite{CFWalsh}.  The Gaussian contact set is taken from the companion tomography paper~\cite{CFSpectomo}.  None of those proofs is repeated here.

The following questions remain explicit. They concern rates, observation design, and nonsmooth peak geometry that the present results do not resolve.

\begin{enumerate}
\item Obtain minimax-optimal rates for random-bank estimation under natural peak classes.
\item Learn a frequency law adaptively from data with valid sample splitting or a uniform same-sample guarantee.
\item Determine whether the Gaussian Morse--Bott calibration yields optimal computational designs beyond the local asymptotic regime.
\item Extend Walsh calibration to unknown secret imbalance, dependent traces, or structured missing-spectrum assumptions.
\item Separate the cost of observing a complete high-dimensional parity vector from the statistical cost after the parity bit is available.
\item Determine sharp fluctuation bounds for the exact-integral $L^p(W)$ estimator, including whether linearization improves the current $n^{-1/3}$ sufficient rate and when root-$n$ behavior holds.
\item Characterize the limiting law and bootstrap validity when the active peak set contains genuinely non-equivalent maximizers or a manifold.  The symmetry pair $\pm t_*$ alone does not imply nonnormality or bootstrap failure.
\end{enumerate}

Empirical-characteristic-function independence tests have a classical history~\cite{Csorgo,Feuerverger}.  The maximum-norm characteristic-function dependence functional is studied directly by Daniu\v{s}is et al.~\cite{Daniusis}.  Random-frequency and finite-feature methods have substantial prior art, including Epps--Singleton~\cite{EppsSingleton}, random-frequency two-sample tests of Chwialkowski et al.~\cite{Chwialkowski}, and finite-set independence testing of Jitkrittum et al.~\cite{Jitkrittum}.  Our bank construction is elementary Monte Carlo discretization rather than a claim to a new random-feature formalism.  The relative-entropy derivative identity is a standard exponential-tilting calculation related to entropy methods~\cite{Gross}.  Hoeffding, McDiarmid, Bretagnolle--Huber, and the Morse--Bott tube argument~\cite{Gray} are standard tools; the contribution claimed here is the precise organization of their consequences for this extremal CF estimation problem.  No exhaustive world-priority claim is made.

Weighted $L^2$/MMD statistics, unbiased $U$-statistics, and Hilbert-space null asymptotics form a different statistical experiment and are left to a separate reserve.  Historical structured-leakage simulations are not used because their full raw evidence and scripts were not recovered in the available source package.

\section*{AI-assisted preparation}

AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.


\begin{thebibliography}{99}
\bibitem{CFProfile}
A.~Martinevski,
\emph{A sharp universal profile for multivariate characteristic-function factorization}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355587}{doi:10.5281/zenodo.23355587}.

\bibitem{CFStatistics}
A.~Martinevski,
\emph{Truncation, Sampling, and Huber Geometry for Supremum Characteristic-Function Independence Testing}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355657}{doi:10.5281/zenodo.23355657}.

\bibitem{CFSpectomo}
A.~Martinevski,
\emph{Observable quotients and deterministic inverse tomography for characteristic-function interactions}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355619}{doi:10.5281/zenodo.23355619}.

\bibitem{CFWalsh}
A.~Martinevski,
\emph{Query-Relative Walsh Compression: Sharp Punctured Norms and Signed Bent-Orbit Recovery}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355709}{doi:10.5281/zenodo.23355709}.

\bibitem{Csorgo}
S.~Cs\"org\H{o},
Testing for independence by the empirical characteristic function,
\emph{J. Multivariate Anal.} \textbf{16} (1985), 290--299.

\bibitem{Feuerverger}
A.~Feuerverger,
A consistent test for bivariate dependence,
\emph{International Statistical Review} \textbf{61} (1993), 419--433.

\bibitem{Daniusis}
P.~Daniu\v{s}is, S.~Juneja, L.~Kuzma and V.~Marcinkevi\v{c}ius,
Measuring Statistical Dependence via Characteristic Function IPM,
\emph{Entropy} \textbf{27} (2025), 1254.

\bibitem{CsorgoTotik}
S.~Cs\"org\H{o} and V.~Totik,
On how long interval is the empirical characteristic function uniformly consistent?,
\emph{Acta Sci. Math. (Szeged)} \textbf{45} (1983), 141--149.

\bibitem{EppsSingleton}
T.~W.~Epps and K.~J.~Singleton,
An omnibus test for the two-sample problem using the empirical characteristic function,
\emph{J. Stat. Comput. Simul.} \textbf{26} (1986), 177--203.

\bibitem{Chwialkowski}
K.~Chwialkowski, A.~Ramdas, D.~Sejdinovic, and A.~Gretton,
Fast two-sample testing with analytic representations of probability measures,
\emph{Adv. Neural Inf. Process. Syst.} \textbf{28} (2015).

\bibitem{Jitkrittum}
W.~Jitkrittum, Z.~Szab\'o, and A.~Gretton,
An adaptive test of independence with analytic kernel embeddings,
\emph{Proc. ICML} (2017), 1742--1751.

\bibitem{Gross}
L.~Gross,
Logarithmic Sobolev inequalities,
\emph{Amer. J. Math.} \textbf{97} (1975), 1061--1083.

\bibitem{Hoeffding}
W.~Hoeffding,
Probability inequalities for sums of bounded random variables,
\emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), 13--30.

\bibitem{McDiarmid}
C.~McDiarmid,
On the method of bounded differences,
in \emph{Surveys in Combinatorics 1989}, London Math. Soc. Lecture Note Ser. 141,
Cambridge University Press, 1989, pp. 148--188.

\bibitem{Gray}
A.~Gray,
\emph{Tubes}, second edition,
Progress in Mathematics 221, Birkh\"auser, 2004.

\bibitem{BahadurSavage}
R.~R.~Bahadur and L.~J.~Savage,
The nonexistence of certain statistical procedures in nonparametric problems,
\emph{Ann. Math. Statist.} \textbf{27} (1956), 1115--1122.

\bibitem{Donoho1988}
D.~L.~Donoho,
One-sided inference about functionals of a density,
\emph{Ann. Statist.} \textbf{16} (1988), 1390--1420.

\bibitem{Tsybakov}
A.~B. Tsybakov,
\emph{Introduction to Nonparametric Estimation},
Springer, 2009.
\end{thebibliography}
\end{document}